\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{mathpazo.sty}{\usepackage{mathpazo}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx,booktabs,longtable,array,microtype,enumitem,tikz}
\usepackage{tocloft}
\renewcommand{\cftsecfont}{\normalfont}
\renewcommand{\cftsecpagefont}{\normalfont}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Sharp growth in the noncommutative arithmetic-geometric mean inequality of Recht and Re},pdfauthor={Eren Ercan},pdfsubject={Matrix analysis and operator inequalities}}
\graphicspath{{./}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{tr}

\DeclareMathOperator{\spn}{span}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\EE}{\mathbb E}
\newcommand{\SG}{\mathfrak S}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}

\newcommand{\ff}[2]{[#1]_{#2}}
\newcommand{\T}{\mathsf T}
\title{\vspace{-2.7em}Sharp growth in the noncommutative arithmetic--geometric\protect\\ mean inequality of Recht and R\'e}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{\small 24 December 2026\vspace{-1.25em}}

\begin{document}
\maketitle
\begin{abstract}
For positive semidefinite matrices $A_1,\dots,A_n$ and $1\le m\le n$ let $\eta_{n,m}$ be the best constant in
\[
 \Bigl\|\frac{(n-m)!}{n!}\sum_{i_1,\dots,i_m\text{ distinct}}A_{i_1}A_{i_2}\cdots A_{i_m}\Bigr\|\le\eta_{n,m}\,\Bigl\|\frac{A_1+\cdots+A_n}n\Bigr\|^m .
\]
Recht and R\'e conjectured in 2012 that $\eta_{n,m}=1$, so that sampling without replacement is on average never worse than sampling with replacement. We determine how fast the conjecture fails. For all $1\le m\le n$
\[
 m^{-3/2}\,Q_{n,m}\le\eta_{n,m}\le\sqrt3\,Q_{n,m},\qquad Q_{n,m}=\prod_{j=1}^{m-1}\Bigl(1-\frac{j^2}{n^2}\Bigr)^{-1/2}.
\]
For a full pass over the $n$ matrices in random order the failure is exponential, with the rate
\[
 \lim_{n\to\infty}\eta_{n,n}^{1/n}=\frac e2 .
\]
For $m$ of order $n^{2/3}$ the conjecture holds up to a constant factor, and for $m\ge2(n^2\log n)^{1/3}$ the constants are unbounded.

The lower bound comes from random projections. We prove a closed formula for the expected cyclic product $\EE\,P_{12}P_{23}\cdots P_{m1}$ of the entries of a uniformly distributed projection $P$. As a function of the rank it is an orthogonal polynomial on $\{1,\dots,n-1\}$. The upper bound is dual and uses the orthogonal polynomials of Chebyshev on $\{0,1,\dots,n\}$. Explicit real $n\times n$ matrices show in addition that
\[
 \eta_{n,m}\ge\Bigl(\frac{\cos(\pi/m)}{1-1/n}\Bigr)^m ,
\]
so the conjecture fails for every $n\ge5$ and every $m$ between $\frac{\pi}{\sqrt2}\sqrt n$ and $n$.
\end{abstract}

{\small\setlength{\parskip}{0pt}\renewcommand{\cftsecfont}{\normalfont\small}\renewcommand{\cftsecpagefont}{\normalfont\small}\tableofcontents}
\clearpage
\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
Throughout $1\le m\le n$, and $\eta_{n,m}$ is the best constant in \eqref{eq:RR}.

\renewcommand{\arraystretch}{1.32}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.55\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
Range & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Range & Conclusion & Statement and proof\\
\midrule
\endhead
All $n$ and $m$ & $m^{-3/2}Q_{n,m}\le\eta_{n,m}\le\sqrt3\,Q_{n,m}$ with $Q_{n,m}=\prod_{j<m}(1-j^2/n^2)^{-1/2}$ & \hyperref[thm:main]{Theorem~\ref*{thm:main}}\newline\hyperref[sec:upper]{upper}, \hyperref[sec:lower]{lower bound}\\
$m=n$ & $\eta_{n,n}^{1/n}\to\frac e2$, and $\eta_{n,n}$ lies between $\frac{1+o(1)}{\sqrt\pi\,n^{3/2}}\bigl(\frac e2\bigr)^n$ and $\frac{\sqrt2+o(1)}{\sqrt{\pi n}}\bigl(\frac e2\bigr)^n$ & \hyperref[thm:growth]{Theorem~\ref*{thm:growth}(i)}\newline\hyperref[sec:growth]{proof}\\
$m/n\to\alpha$ & $\eta_{n,m}^{1/n}\to e^{\psi(\alpha)}$, $\psi(\alpha)=\alpha+\frac{1-\alpha}2\log(1-\alpha)-\frac{1+\alpha}2\log(1+\alpha)$ & \hyperref[thm:growth]{Theorem~\ref*{thm:growth}(ii)}\newline\hyperref[sec:growth]{proof}\\
$m\le Cn^{2/3}$ & $\eta_{n,m}$ is bounded & \hyperref[thm:growth]{Theorem~\ref*{thm:growth}(iii)}\\
$m\ge2(n^2\log n)^{1/3}$ & $\eta_{n,m}\to\infty$ & \hyperref[thm:growth]{Theorem~\ref*{thm:growth}(iii)}\\
$\frac{\pi}{\sqrt2}\sqrt n\le m\le n$, $n\ge5$ & $\eta_{n,m}\ge\bigl(\cos\frac\pi m/(1-\frac1n)\bigr)^m>1$, by explicit real $n\times n$ matrices & \hyperref[thm:explicit]{Theorem~\ref*{thm:explicit}}\newline\hyperref[sec:explicit]{proof}\\
\midrule
Uniform random projection $P$ of rank $d$ in $\C^n$ & $\displaystyle\EE\,P_{12}P_{23}\cdots P_{m1}=\frac1{m!}\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k\frac{\binom{d+m-1-k}m}{\binom{n+m-1-k}m}$, a polynomial in $d$ that is orthogonal to all polynomials of degree at most $m-3$ on $\{0,\dots,n\}$ & \hyperref[thm:haar]{Theorem~\ref*{thm:haar}}\newline\hyperref[sec:haar]{proof}\\
$m=n$ & $\displaystyle\EE\,P_{12}P_{23}\cdots P_{n1}=(-1)^{d-1}\binom{n-2}{d-1}\frac{(n-1)!}{(2n-1)!}$ & \hyperref[thm:haar]{Theorem~\ref*{thm:haar}}\newline\hyperref[sec:haar]{proof}\\
\midrule
$m\le7$ & Numerical values of $\eta_{n,m}$. Seven pairs with $m\le7$ are proved to fail, and no others were detected numerically; for those seven $\cos\frac\pi m>1-\frac1n$ & \hyperref[sec:small]{Section~\ref*{sec:small}}\\
\bottomrule
\end{longtable}}

\section{Introduction}\label{sec:intro}
\subsection{The inequality}
For nonnegative numbers $a_1,\dots,a_n$ Maclaurin's inequality says that the average of $a_{i_1}\cdots a_{i_m}$ over distinct indices is at most $\bigl(\frac{a_1+\cdots+a_n}n\bigr)^m$. For positive semidefinite matrices put
\[
 X_m(A)=\frac{(n-m)!}{n!}\sum_{\substack{i_1,\dots,i_m\in\{1,\dots,n\}\\\text{distinct}}}A_{i_1}A_{i_2}\cdots A_{i_m},\qquad 1\le m\le n .
\]
Recht and R\'e conjectured \cite{RR} that
\begin{equation}\label{eq:RR}
 \norm{X_m(A)}\le\eta\,\Bigl\|\frac{A_1+\cdots+A_n}n\Bigr\|^m\qquad\text{with }\eta=1 .
\end{equation}
They were led to it by stochastic gradient descent and by the method of Kaczmarz, where a random product of $m$ matrices describes $m$ steps. If the indices are drawn with replacement, the expected product is $\bigl(\frac1n\sum A_i\bigr)^m$. If they are drawn without replacement, as in practice, it is $X_m(A)$.

The conjecture is true for $m\le3$ \cite{RR,Zhang,LaiLim}, see also \cite{IKW}, and for $n\ge2\lceil m/2\rceil^2$ \cite{Zhong}. It fails for $n=m=5$. This was discovered by Lai and Lim with semidefinite programming \cite{LaiLim}, and De Sa gave explicit counterexamples, in which the ratio of the two sides stays bounded \cite{DeSa}. We determine the size of the best constant. Let $\eta_{n,m}$ be the smallest $\eta$ for which \eqref{eq:RR} holds for all positive semidefinite matrices $A_1,\dots,A_n$ of any size. The choice $A_i=1$ shows $\eta_{n,m}\ge1$. Let
\[
 Q_{n,m}=\prod_{j=1}^{m-1}\Bigl(1-\frac{j^2}{n^2}\Bigr)^{-1/2}.
\]

\begin{theorem}[Main theorem]\label{thm:main}
For all $1\le m\le n$
\begin{equation}\label{eq:main}
 m^{-3/2}\,Q_{n,m}\le\eta_{n,m}\le\sqrt3\,Q_{n,m}.
\end{equation}
\end{theorem}

The product $Q_{n,m}$ is close to $\exp(m^3/6n^2)$ as long as $m$ is small compared with $n$, and it is exponentially large when $m$ is proportional to $n$. Put
\begin{equation}\label{eq:psi}
 \psi(\alpha)=\alpha+\frac{1-\alpha}2\log(1-\alpha)-\frac{1+\alpha}2\log(1+\alpha)=\frac{\alpha^3}{2\cdot3}+\frac{\alpha^5}{4\cdot5}+\frac{\alpha^7}{6\cdot7}+\cdots,\qquad 0\le\alpha\le1,
\end{equation}
with $\psi(1)=1-\log2$.

\begin{theorem}[Growth]\label{thm:growth}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt,topsep=3pt]
\item For $m=n$ and every $1\le d\le n-1$
\[
 \frac{n^n}d\binom{n-2}{d-1}\frac{(n-1)!}{(2n-1)!}\le\eta_{n,n}\le\frac{n^n}{2^{n-1}n!}\le\Bigl(\frac e2\Bigr)^n .
\]
With $d=\lfloor n/2\rfloor$ the left side is $\frac{1+o(1)}{\sqrt\pi\,n^{3/2}}\bigl(\frac e2\bigr)^n$. Hence $\displaystyle\lim_{n\to\infty}\eta_{n,n}^{1/n}=\sup_n\eta_{n,n}^{1/n}=\frac e2$.
\item $m^{-3/2}e^{n\psi((m-1)/n)}\le\eta_{n,m}\le\sqrt3\,e^{n\psi(m/n)}$ for all $1\le m\le n$. If $m/n\to\alpha$, then $\eta_{n,m}^{1/n}\to e^{\psi(\alpha)}$.
\item $\eta_{n,m}\le\sqrt3\,\exp\bigl(\frac{m^3}{6(n^2-m^2)}\bigr)$ for $m<n$. So $\eta_{n,m}$ is bounded on the set $m\le Cn^{2/3}$, for every $C$. If $n\to\infty$ and $m\ge2(n^2\log n)^{1/3}$, then $\eta_{n,m}\to\infty$.
\end{enumerate}
\end{theorem}

\begin{figure}[!t]
\centering
\input{fig_plane.tex}
\caption{\textbf{How badly the conjecture of Recht and R\'e fails.} Left: all pairs $m\le n$ up to $n=10^6$. The colours show $Q_{n,m}$, which is the best constant up to a factor between $m^{-3/2}$ and $\sqrt3$. Below the green line the inequality holds with constant $1$. Above the orange line it fails by Theorem~\ref{thm:explicit}. Right: the exponential rate $e^{\psi(\alpha)}$ for $m=\alpha n$. The bands are the $n$-th roots of the bounds in \eqref{eq:main} for $n=30$ and $n=300$.}
\label{fig:plane}
\end{figure}

So a random order of all $n$ matrices can be worse than independent sampling by the factor $(e/2)^n$ up to a power of $n$, and never by more. Figure~\ref{fig:plane} shows the general picture. For the averages of the norms $\norm{A_{i_1}\cdots A_{i_m}}$, a different quantity, the corresponding rate for $m=n$ is $e$ \cite{Liu}.

The constants are the same for real symmetric and for complex Hermitian matrices, because $B+iC$ can be replaced by $\bigl(\begin{smallmatrix}B&-C\\C&B\end{smallmatrix}\bigr)$. The upper bounds hold for bounded positive operators with the same proof.

\subsection{Random projections}
The matrices for the lower bound have rank one. Let $P$ be an orthogonal projection of rank $d$ in $\C^n$ and let $q_i=Pe_i$ be the projections of the standard basis vectors. On the range of $P$ the matrices $A_i=q_iq_i^*$ satisfy $\sum_iA_i=1$, and the trace of a product is a cyclic product of entries of $P$,
\begin{equation}\label{eq:trace}
 \Tr A_{i_1}A_{i_2}\cdots A_{i_m}=P_{i_1i_2}P_{i_2i_3}\cdots P_{i_mi_1}.
\end{equation}
The key point is that its expected value can be computed.

\begin{theorem}[Cyclic products of a random projection]\label{thm:haar}
Let $P$ be uniformly distributed on the projections of rank $d$ in $\C^n$, and let $i_1,\dots,i_m$ be distinct, $1\le m\le n$. Then
\begin{equation}\label{eq:haar}
 h_{n,m}(d):=\EE\,P_{i_1i_2}P_{i_2i_3}\cdots P_{i_mi_1}=\frac1{m!}\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k\,\frac{\binom{d+m-1-k}m}{\binom{n+m-1-k}m}.
\end{equation}
For $m\ge2$ one has $h_{n,m}(0)=h_{n,m}(n)=0$, and $h_{n,m}(d)/(d(n-d))$ is a polynomial of degree $m-2$ in $d$ that is orthogonal to all polynomials of smaller degree on $\{1,\dots,n-1\}$ with the weight $d(n-d)$. Moreover
\begin{equation}\label{eq:sumsq}
 \sum_{d=1}^{n-1}\frac{h_{n,m}(d)^2}{d(n-d)}=\frac{(n-m)!}{m(m-1)(2m-1)\,(n+m-1)!},\qquad
 h_{n,n}(d)=(-1)^{d-1}\binom{n-2}{d-1}\frac{(n-1)!}{(2n-1)!}.
\end{equation}
\end{theorem}

For $m=2$ the formula is $\EE|P_{12}|^2=\frac{d(n-d)}{n(n^2-1)}$. The signs of $h_{n,n}(d)$ alternate with the rank $d$, although every average of commuting positive matrices is positive.

\subsection{Explicit matrices}
For $m=n$ the lower bound in Theorem~\ref{thm:growth}(i) exceeds $1$ from $n=15$ on. The following matrices violate the conjecture from $n=5$ on. They extend the example of De Sa and occur in \cite{Zhong}, where they show that the inequality fails if $n$ is smaller than about $2(m-1)^2/\pi^2$. Let $u=\frac1{\sqrt n}(1,\dots,1)^\T\in\R^n$ and let $v_i=\sqrt{\frac n{n-1}}\bigl(e_i-\frac1{\sqrt n}u\bigr)$, $1\le i\le n$. These are $n$ unit vectors in $u^\perp$ with $\sum_iv_i=0$. For $-\frac1{n-2}\le\varepsilon\le1$ put $r=\sqrt{1+(n-2)\varepsilon}$ and
\begin{equation}\label{eq:family}
 A_i=uu^\T+r\,(uv_i^\T+v_iu^\T)+(1-\varepsilon)(1-uu^\T)+(n-1)\varepsilon\,v_iv_i^\T .
\end{equation}

\begin{theorem}\label{thm:explicit}
Let $n\ge3$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt,topsep=3pt]
\item The matrices \eqref{eq:family} are positive semidefinite with $\frac1n\sum_iA_i=1$, and $X_m(A)u=R_{n,m}(\varepsilon)\,u$ with
\begin{equation}\label{eq:R}
 R_{n,m}(\varepsilon)=\bigl(M^m\bigr)_{11},\qquad M=\begin{pmatrix}1&-\rho\\\rho&1-2\varepsilon\end{pmatrix},\qquad\rho^2=\frac{1+(n-2)\varepsilon}{n-1}.
\end{equation}
\item If $m\ge3$ and $\cos\frac\pi m>1-\frac1n$, then $1-\varepsilon=\frac n{n-1}\cos^2\frac\pi m$ gives
\[
 X_m(A)\,u=-\Bigl(\frac{\cos(\pi/m)}{1-1/n}\Bigr)^m\,u .
\]
So $\eta_{n,m}\ge\bigl(\frac{\cos(\pi/m)}{1-1/n}\bigr)^m>1$. The condition is satisfied for $n\ge5$ and $\frac\pi{\sqrt2}\sqrt n\le m\le n$.
\item For $n=m=5$ the choice $\varepsilon=\frac{87-5\sqrt{249}}{192}$ gives
\[
 \eta_{5,5}\ge\frac{625\,(9033+581\sqrt{249})}{9437184}=1.2054062790\ldots
\]
\end{enumerate}
\end{theorem}

The number in (iii) agrees with the optimal value $144.6488/120$ that Lai and Lim computed for $n=m=5$. The mechanism of (ii) is visible in Figure~\ref{fig:small}. Each additional factor turns the vector $u$ by a fixed angle and stretches it a little. After $m$ factors it points to $-u$ and is longer than $1$.

\subsection{Two dual problems}
Both sides of \eqref{eq:main} are extremal problems for polynomials on consecutive integers, see Figure~\ref{fig:dual}.

\emph{Upper bound.} The average $X_m(A)$ is a signed combination of $f(S_I)$, where $S_I=\sum_{i\in I}A_i$ and $f$ is a monic polynomial of degree $m$. The coefficients depend only on the size of $I$. The combination works if they annihilate all polynomials of degree less than $m$ on $\{0,1,\dots,n\}$. This leads to the monic polynomial of degree $m$ that deviates least from zero on these $n+1$ points. Compared with the Chebyshev polynomial of an interval of length $n$ its maximum is smaller, by a factor of order $Q_{n,m}$.

\emph{Lower bound.} The expected cyclic product $h_{n,m}(d)$ is a polynomial in the rank $d$ that is orthogonal on $\{1,\dots,n-1\}$. Its norm is given by \eqref{eq:sumsq}, and after multiplication by $n^m$ it is again of order $Q_{n,m}$ up to a power of $m$.

\begin{figure}[!t]
\centering
\input{fig_dual.tex}
\caption{\textbf{The two polynomials behind the bounds}, for $n=24$ and $m=14$. Left: the monic polynomial of degree $m$ with the smallest maximum on $\{0,\dots,n\}$, divided by this maximum. It takes the values $\pm1$ at $m+1$ points. Right: $h_{n,m}(d)/\min(d,n-d)$, the expected value of the average trace for random projections of rank $d$, in units of its maximum.}
\label{fig:dual}
\end{figure}

\section{The upper bound}\label{sec:upper}
We write $\ff ak=a(a-1)\cdots(a-k+1)$. Let $E_m(n)$ be the minimum of $\max_{0\le s\le n}|p(s)|$ over all monic real polynomials $p$ of degree $m$, the maximum being over the integers $s=0,1,\dots,n$.

\begin{proposition}\label{prop:upper}
$\displaystyle\eta_{n,m}\le\frac{2^{1-2m}\,n^m}{E_m(n)}$ for $1\le m\le n$.
\end{proposition}
\begin{proof}
Both sides of \eqref{eq:RR} are homogeneous, so let $\norm{\sum_iA_i}=1$. For $I\subset\{1,\dots,n\}$ put $S_I=\sum_{i\in I}A_i$. Then $0\le S_I\le1$.

By duality there are real numbers $\beta(0),\dots,\beta(n)$ with
\begin{equation}\label{eq:beta}
 \sum_{s=0}^n\beta(s)p(s)=0\ \ (\deg p<m),\qquad\sum_{s=0}^n\beta(s)s^m=1,\qquad\sum_{s=0}^n|\beta(s)|=\frac1{E_m(n)}.
\end{equation}
Let $f(x)=2^{1-2m}T_m(2x-1)$ with the Chebyshev polynomial $T_m$. This polynomial is monic of degree $m$, and $|f|\le2^{1-2m}$ on $[0,1]$. We claim that
\begin{equation}\label{eq:incl}
 X_m(A)=\sum_{I}\binom n{|I|}^{-1}\beta(|I|)\,f(S_I).
\end{equation}
Expand $f(S_I)$ into words $A_{i_1}\cdots A_{i_l}$ with $l\le m$. A word whose letters form a set $J$ with $|J|=r$ occurs in $S_I^l$ if and only if $J\subset I$. In $\sum_I\binom n{|I|}^{-1}\beta(|I|)S_I^l$ its coefficient is therefore
\[
 \sum_{s=r}^n\frac{\binom{n-r}{s-r}}{\binom ns}\,\beta(s)=\frac1{\ff nr}\sum_{s=0}^n\ff sr\,\beta(s).
\]
By \eqref{eq:beta} this is $0$ for $r<m$ and $1/\ff nm$ for $r=m$. Words with $m$ different letters occur only for $l=m$, with coefficient $1$ in $f$. This proves \eqref{eq:incl}. There are $\binom ns$ sets of size $s$, so
\[
 \norm{X_m(A)}\le2^{1-2m}\sum_{s=0}^n|\beta(s)|=\frac{2^{1-2m}}{E_m(n)},
\]
and $\bigl\|\frac1n\sum_iA_i\bigr\|^m=n^{-m}$.
\end{proof}

For $m=n$ the numbers $\beta(s)=(-1)^{n-s}\binom ns/n!$ are determined by the first two conditions in \eqref{eq:beta}. So $E_n(n)=n!/2^n$ and
\begin{equation}\label{eq:upn}
 \eta_{n,n}\le\frac{n^n}{2^{n-1}n!}.
\end{equation}
For $m<n$ we use the polynomials that are orthogonal on $\{0,1,\dots,n\}$ with equal weights, which are also due to Chebyshev.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
A maximum is at least the quadratic mean. Among the monic polynomials of degree $m$ the sum $\sum_{s=0}^np(s)^2$ is smallest for the multiple $\frac{(m!)^2}{(2m)!}t_m$ of the discrete Chebyshev polynomial $t_m$, for which \cite[Section~2.8]{Szego}
\[
 \sum_{s=0}^nt_m(s)^2=\frac{n+1}{2m+1}\prod_{j=1}^m\bigl((n+1)^2-j^2\bigr).
\]
Hence
\[
 E_m(n)^2\ge\frac1{2m+1}\binom{2m}m^{-2}\prod_{j=1}^m\bigl((n+1)^2-j^2\bigr).
\]
Since $(n+1)^2-j^2\ge n^2-(j-1)^2$ for $1\le j\le m\le n$, Proposition~\ref{prop:upper} gives
\[
 \eta_{n,m}^2\le a_m\prod_{j=1}^m\frac{n^2}{(n+1)^2-j^2}\le a_m\,Q_{n,m}^2,\qquad a_m=4(2m+1)\Bigl(4^{-m}\binom{2m}m\Bigr)^2 .
\]
Here $a_1=3$ and $\frac{a_{m+1}}{a_m}=\frac{(2m+1)(2m+3)}{(2m+2)^2}<1$, so $a_m\le3$.
\end{proof}

The numbers $E_m(n)$ and the polynomials that attain them are classical, see \cite{CR,Rakhmanov} for their behaviour as $n\to\infty$.

\section{Cyclic products of a random projection}\label{sec:haar}
\begin{proof}[Proof of Theorem~\ref{thm:haar}, formula \eqref{eq:haar}]
\emph{Schur--Weyl duality.} Let $W_\pi$, $\pi\in\SG_m$, be the operators that permute the factors of $(\C^n)^{\otimes m}$. The operator $\EE\,P^{\otimes m}$ commutes with all $W_\pi$ and with all $U^{\otimes m}$, $U$ unitary. Hence
\[
 \EE\,P^{\otimes m}=\sum_{\lambda\vdash m}c_\lambda\Pi_\lambda,\qquad\Pi_\lambda=\frac{f^\lambda}{m!}\sum_{\pi\in\SG_m}\chi^\lambda(\pi)W_\pi ,
\]
where $\chi^\lambda$ is the irreducible character, $f^\lambda=\chi^\lambda(1)$ and $\Pi_\lambda$ is the projection onto the isotypic component of $\lambda$. Comparing traces gives $c_\lambda=s_\lambda(1^d)/s_\lambda(1^n)$ with the Schur functions $s_\lambda$. The denominators do not vanish because $m\le n$.

\emph{One permutation survives.} Let $x=e_{i_1}\otimes\cdots\otimes e_{i_m}$ and let $c$ be the $m$-cycle with $W_cx=e_{i_2}\otimes\cdots\otimes e_{i_m}\otimes e_{i_1}$. Since the $i_j$ are distinct, $\ip x{W_\pi W_cx}=0$ unless $\pi=c^{-1}$. So
\[
 \EE\prod_{j=1}^mP_{i_ji_{j+1}}=\ip x{\EE\,P^{\otimes m}\,W_cx}=\frac1{m!}\sum_{\lambda\vdash m}\frac{s_\lambda(1^d)}{s_\lambda(1^n)}\,f^\lambda\chi^\lambda(c^{-1}),\qquad i_{m+1}=i_1 .
\]

\emph{Hooks.} The value of $\chi^\lambda$ at an $m$-cycle is $(-1)^k$ if $\lambda=(m-k,1^k)$ is a hook, and $0$ otherwise. For this hook $f^\lambda=\binom{m-1}k$, and its boxes have the contents $-k,\dots,m-k-1$. By the hook-content formula \cite[Section~7.21]{Stanley}
\[
 \frac{s_\lambda(1^d)}{s_\lambda(1^n)}=\prod_{j=-k}^{m-k-1}\frac{d+j}{n+j}=\frac{\binom{d+m-1-k}m}{\binom{n+m-1-k}m}.
\]
This is \eqref{eq:haar}.
\end{proof}

From now on $m\ge2$, and $h=h_{n,m}$ denotes the polynomial in $d$ on the right side of \eqref{eq:haar}.

\begin{lemma}\label{lem:orth}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt,topsep=2pt]
\item $h(0)=h(n)=0$, and the coefficient of $d^m$ in $h$ is $\displaystyle(-1)^{m-1}\frac{(2m-2)!\,(n-m)!}{m!\,(m-1)!\,(n+m-1)!}$.
\item If $q$ is a polynomial of degree at most $m-3$, then $\sum_{d=0}^nh(d)q(d)=0$. If $q$ is monic of degree $m-2$, then
\[
 \sum_{d=0}^nh(d)q(d)=(-1)^m\frac{(m-1)!\,(m-2)!}{(2m-1)!}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $d=0$ all terms vanish. For $d=n$ the sum is $\sum_k(-1)^k\binom{m-1}k=0$. The coefficient of $d^m$ is
\[
 \frac1{m!}\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k\frac{(n-1-k)!}{(n+m-1-k)!}
 =\frac1{m!\,(m-1)!}\int_0^1\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k\,x^{n-1-k}(1-x)^{m-1}\,dx .
\]
Since $\sum_k(-1)^k\binom{m-1}kx^{-k}=(-1)^{m-1}x^{1-m}(1-x)^{m-1}$, it equals
\[
 \frac{(-1)^{m-1}}{m!\,(m-1)!}\int_0^1x^{n-m}(1-x)^{2m-2}\,dx=(-1)^{m-1}\frac{(2m-2)!\,(n-m)!}{m!\,(m-1)!\,(n+m-1)!}.
\]

(ii) The polynomials $q_j(d)=\binom{n-d+j}j$, $j=0,1,\dots$, have degree $j$ and leading coefficient $(-1)^j/j!$. Comparing coefficients in
\[
 \frac{y^{k+1}}{(1-y)^{m+1}}\cdot\frac1{(1-y)^{j+1}}=\frac{y^{k+1}}{(1-y)^{m+j+2}}
\]
we obtain $\sum_{d=0}^n\binom{d+m-1-k}m\,q_j(d)=\binom{n+m+j-k}{m+j+1}$. Therefore
\begin{align*}
 \sum_{d=0}^nh(d)q_j(d)&=\frac1{m!}\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k\,g_j(k),\\
 g_j(k)&=\binom{n+m+j-k}{m+j+1}\binom{n+m-1-k}m^{-1}=\frac{m!}{(m+j+1)!}\prod_{i=0}^j(n+m+i-k).
\end{align*}
The function $g_j$ is a polynomial in $k$ of degree $j+1$ with leading coefficient $(-1)^{j+1}\frac{m!}{(m+j+1)!}$. The alternating sum annihilates all powers $k^a$ with $a<m-1$, and it maps $k^{m-1}$ to $(-1)^{m-1}(m-1)!$. So the sum is $0$ for $j\le m-3$, and for $j=m-2$ it is $\frac{(m-1)!}{(2m-1)!}$. Divide by the leading coefficient $\frac{(-1)^m}{(m-2)!}$ of $q_{m-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:haar}, second part]
By Lemma~\ref{lem:orth}(i) $h(d)=d(n-d)g(d)$, where $g$ has degree $m-2$ and the leading coefficient of $g$ is the negative of that of $h$. By Lemma~\ref{lem:orth}(ii) $g$ is orthogonal to all polynomials of degree at most $m-3$ with the weight $d(n-d)$, and
\begin{align*}
 \sum_{d=1}^{n-1}\frac{h(d)^2}{d(n-d)}&=\sum_{d=0}^nh(d)g(d)=(-1)^m\frac{(2m-2)!\,(n-m)!}{m!\,(m-1)!\,(n+m-1)!}\cdot(-1)^m\frac{(m-1)!\,(m-2)!}{(2m-1)!}\\
 &=\frac{(n-m)!}{m(m-1)(2m-1)\,(n+m-1)!}.
\end{align*}
Let $m=n$. A function on the $n-1$ points $1,\dots,n-1$ that annihilates all polynomials of degree at most $n-3$ is a multiple of $(-1)^{d-1}\binom{n-2}{d-1}$. Since $\sum_{d=1}^{n-1}(-1)^{d-1}\binom{n-2}{d-1}d^{n-2}=(-1)^n(n-2)!$, the factor is $\frac{(n-1)!}{(2n-1)!}$ by Lemma~\ref{lem:orth}(ii).
\end{proof}

\section{The lower bound}\label{sec:lower}
\begin{proposition}\label{prop:lower}
$\displaystyle\eta_{n,m}\ge n^m\,\frac{|h_{n,m}(d)|}{\min(d,n-d)}$ for $2\le m\le n$ and $1\le d\le n-1$.
\end{proposition}
\begin{proof}
Let $P$ be a random projection of rank $d$. By \eqref{eq:trace} the average of $P_{i_1i_2}\cdots P_{i_mi_1}$ over distinct indices has the expected value $h_{n,m}(d)$. So there is a projection $P$ of rank $d$ for which this average has modulus at least $|h_{n,m}(d)|$. For $1-P$ the entries off the diagonal change their signs, and the modulus of the average is the same. Let $P'$ be the one of $P$ and $1-P$ that has rank $d'=\min(d,n-d)$, and let $A_i=q_iq_i^*$, $q_i=P'e_i$, on the range of $P'$. Then $\sum_iA_i=1$ and
\[
 \norm{X_m(A)}\ge\frac1{d'}\,|\Tr X_m(A)|\ge\frac{|h_{n,m}(d)|}{d'},\qquad\Bigl\|\frac1n\sum_iA_i\Bigr\|^m=n^{-m}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
For $m=1$ the bound is $1$. Let $m\ge2$ and let $K$ be the largest of the numbers $|h_{n,m}(d)|/\min(d,n-d)$, $1\le d\le n-1$. Since $\frac{\min(d,n-d)}{\max(d,n-d)}\le\frac2n\min(d,n-d)$,
\[
 \sum_{d=1}^{n-1}\frac{h_{n,m}(d)^2}{d(n-d)}\le K^2\sum_{d=1}^{n-1}\frac{\min(d,n-d)}{\max(d,n-d)}\le K^2\,\frac2n\sum_{d=1}^{n-1}\min(d,n-d)\le K^2\,\frac n2 .
\]
Moreover
\begin{equation}\label{eq:Qfact}
 \frac{(n-m)!\;n^{2m-1}}{(n+m-1)!}=\prod_{j=1-m}^{m-1}\frac n{n+j}=\prod_{j=1}^{m-1}\frac{n^2}{n^2-j^2}=Q_{n,m}^2 .
\end{equation}
With \eqref{eq:sumsq} and Proposition~\ref{prop:lower} we obtain
\[
 \eta_{n,m}^2\ge n^{2m}K^2\ge\frac{2\,Q_{n,m}^2}{m(m-1)(2m-1)}\ge\frac{Q_{n,m}^2}{m^3}.\qedhere
\]
\end{proof}

\section{Growth of the constants}\label{sec:growth}
\begin{proof}[Proof of Theorem~\ref{thm:growth}]
(i) The upper bound is \eqref{eq:upn}. Stirling's formula in the form $n!\ge\sqrt{2\pi n}\,(n/e)^n$ gives $\frac{n^n}{2^{n-1}n!}\le\frac{2}{\sqrt{2\pi n}}\bigl(\frac e2\bigr)^n\le\bigl(\frac e2\bigr)^n$. The lower bound is Proposition~\ref{prop:lower} with \eqref{eq:sumsq}. For $d=\lfloor n/2\rfloor$
\[
 \binom{n-2}{d-1}\sim2^{n-2}\sqrt{\frac2{\pi n}},\qquad\frac{(n-1)!}{(2n-1)!}=\frac{2\,n!}{(2n)!}\sim\sqrt2\,\Bigl(\frac e{4n}\Bigr)^n,
\]
so it is asymptotic to $\frac2n\cdot\frac14\sqrt{\frac2{\pi n}}\cdot\sqrt2\,\bigl(\frac e2\bigr)^n=\frac1{\sqrt\pi\,n^{3/2}}\bigl(\frac e2\bigr)^n$. The $n$-th roots of both bounds tend to $\frac e2$, and the upper bound shows $\eta_{n,n}^{1/n}\le\frac e2$ for every $n$.

(ii) The function $\ell(x)=-\frac12\log(1-x^2)$ is increasing on $[0,1)$, and $\int_0^\alpha\ell(x)\,dx=\psi(\alpha)$. Comparing the sum $\log Q_{n,m}=\sum_{j=1}^{m-1}\ell(j/n)$ with the integral gives
\[
 n\,\psi\Bigl(\frac{m-1}n\Bigr)\le\log Q_{n,m}\le n\,\psi\Bigl(\frac mn\Bigr).
\]
Insert this into \eqref{eq:main}. The factors $m^{-3/2}$ and $\sqrt3$ do not influence the limit of the $n$-th root, and $\psi$ is continuous on $[0,1]$.

(iii) Since $\ell(x)\le\frac{x^2}{2(1-x^2)}$ and $\sum_{j<m}j^2\le\frac{m^3}3$, we have $\log Q_{n,m}\le\frac{m^3}{6(n^2-m^2)}$. For $m\le Cn^{2/3}$ and $n\ge8C^3$ this is at most $\frac{2C^3}9$, and for the finitely many other pairs $\eta_{n,m}$ is finite. In the other direction $\ell(x)\ge\frac{x^2}2$ gives
\[
 \log\eta_{n,m}\ge\frac{(m-1)m(2m-1)}{12n^2}-\frac32\log m .
\]
For $m\ge2(n^2\log n)^{1/3}$ the first term is at least $\frac{m^3}{6n^2}(1-\frac2m)$. If $m^3=\kappa n^2\log n$ with $\kappa\ge8$, then $\frac32\log m\le\frac12\log\kappa+\log n+\frac12\log\log n$, and the right side is at least $\bigl(\frac\kappa6(1-\frac2m)-1\bigr)\log n-\frac12\log\kappa-\frac12\log\log n$, which tends to infinity uniformly in $\kappa\ge8$.
\end{proof}

The bound $\sqrt3$ in the range $m\le Cn^{2/3}$ comes from the quadratic mean. If $m^2/n\to0$, then $\eta_{n,m}\to1$: by Markov's inequality for derivatives of polynomials a polynomial $p$ of degree $m$ with $|p|\le1$ on $\{0,\dots,n\}$ is bounded by $(1-m^2/n)^{-1}$ on $[0,n]$, so $E_m(n)\ge(1-m^2/n)\,2^{1-2m}n^m$, and Proposition~\ref{prop:upper} gives $\eta_{n,m}\le(1-m^2/n)^{-1}$.

\section{Explicit matrices}\label{sec:explicit}
\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
(i) \emph{Positivity.} The vectors $v_i$ satisfy $\ip{v_i}{v_j}=-\frac1{n-1}$ for $i\ne j$ and $\sum_iv_iv_i^\T=\frac n{n-1}(1-uu^\T)$. On the orthogonal complement of $\spn(u,v_i)$ the matrix $A_i$ is $1-\varepsilon\ge0$. In the basis $u,v_i$ it is
\[
 \begin{pmatrix}1&r\\r&1-\varepsilon+(n-1)\varepsilon\end{pmatrix}=\begin{pmatrix}1&r\\r&r^2\end{pmatrix}\ge0 .
\]
Further $\sum_iA_i=n\,uu^\T+(1-\varepsilon)n(1-uu^\T)+\varepsilon n(1-uu^\T)=n$.

\emph{The average.} The matrices of the permutations of the coordinates permute the $A_i$. So $X_m(A)$ commutes with them and is a combination of $uu^\T$ and $1-uu^\T$. In particular $u$ is an eigenvector. Let $I$ be a set with $|I|=s$, $1\le s<n$, and put $S_I=\sum_{i\in I}A_i$ and $w=\sum_{i\in I}v_i$. Then
\[
 |w|^2=\frac{s(n-s)}{n-1},\qquad\ip{v_i}w=\frac{n-s}{n-1}\ \ (i\in I),
\]
and therefore
\[
 S_Iu=s\,u+r\,w,\qquad S_Iw=r\,|w|^2\,u+\bigl(s(1-\varepsilon)+\varepsilon(n-s)\bigr)w .
\]
So $\spn(u,w)$ is invariant under $S_I$, and $\ip u{S_I^mu}=(M_s^m)_{11}$ with
\[
 M_s=\begin{pmatrix}s&r|w|\\r|w|&s-(2s-n)\varepsilon\end{pmatrix}.
\]
In $(M_s^m)_{11}$ the entry $r|w|$ occurs in even powers, so this is a polynomial in $s$ of degree at most $m$. Its coefficient of $s^m$ is obtained if the entries of $M_s$ are replaced by their leading terms, that is $r^2|w|^2$ by $-\frac{r^2}{n-1}=-\rho^2$. It equals $R_{n,m}(\varepsilon)$.

On the other hand, average $\ip u{S_I^mu}$ over all $I$ with $|I|=s$. A word $A_{i_1}\cdots A_{i_m}$ with $l$ different letters contributes with the probability $\ff sl/\ff nl$, which has degree $l$ in $s$. The coefficient of $s^m$ comes from the words with $m$ different letters and is $\ip u{X_m(A)u}$. Both polynomials agree for $1\le s<n$ and for $s=0,n$, which is $n+1$ values, so $\ip u{X_m(A)u}=R_{n,m}(\varepsilon)$.

(ii) The eigenvalues of $M$ are $1-\varepsilon\pm\sqrt{\varepsilon^2-\rho^2}$, and their product is
\[
 1-2\varepsilon+\rho^2=\frac n{n-1}(1-\varepsilon).
\]
Let $1-\varepsilon=\frac n{n-1}\cos^2\frac\pi m$. Then $-\frac1{n-1}\le\varepsilon<1$, which is in the admissible range. The product of the eigenvalues is $\kappa^2$ with $\kappa=\frac n{n-1}\cos\frac\pi m$, and half of their sum is $\kappa\cos\frac\pi m$. So they are $\kappa e^{\pm i\pi/m}$, and $M^m=-\kappa^m$. This gives $R_{n,m}(\varepsilon)=-\kappa^m$, and $\kappa>1$ by assumption.

If $m\ge\frac\pi{\sqrt2}\sqrt n$, then $1-\cos\frac\pi m<\frac{\pi^2}{2m^2}\le\frac1n$. The interval $[\frac\pi{\sqrt2}\sqrt n,n]$ is not empty for $n\ge\frac{\pi^2}2$, that is for $n\ge5$.

(iii) For $n=m=5$ one finds
\[
 R_{5,5}(\varepsilon)=-\tfrac1{16}(1-\varepsilon)^2(1+4\varepsilon)(19-24\varepsilon).
\]
Its derivative vanishes for $\varepsilon=1$ and for $192\varepsilon^2-174\varepsilon+7=0$. The smaller root of this equation is the value in the theorem.
\end{proof}

\begin{figure}[!t]
\centering
\input{fig_small.tex}
\caption{\textbf{Why the inequality fails, and where.} Left: the vectors $M^k\binom10$ for $n=20$, $m=14$ and the value of $\varepsilon$ in Theorem~\ref{thm:explicit}(ii). After $m$ steps of the angle $\pi/m$ the vector is $-1.437\ldots$ times the first one. Right: the pairs with $m\le7$. The numbers are the computed best constants that are larger than $1$. These seven failures are proved by Theorem~\ref{thm:explicit}; no other failures were detected numerically in this range.}
\label{fig:small}
\end{figure}

For $\varepsilon=0$ one obtains the ratio in the example of De Sa. Here $R_{n,m}(0)$ is the real part of $\bigl(1+\frac i{\sqrt{n-1}}\bigr)^m$, and for $n=m=5$ it is $-\frac{19}{16}$. For $n=m\to\infty$ the bound in (ii) tends to $e$, while $\eta_{n,n}$ grows like $(e/2)^n$ up to a power of $n$. So the matrices \eqref{eq:family} are far from optimal for large $n=m$. For $m$ of order $\sqrt n$ they give the largest ratios that we know.

\section{The first cases}\label{sec:small}
For given $n$ and $m$ the constant $\eta_{n,m}$ is the value of a finite semidefinite program. Let $k=\lfloor m/2\rfloor$. Consider linear functionals $\omega$ on the noncommutative polynomials of degree at most $2k+1$ in $y_1,\dots,y_n$ with $\omega(1)=1$, with
\[
 \omega(p^*y_ip)\ge0,\qquad\omega\Bigl(p^*\Bigl(n-\sum_jy_j\Bigr)p\Bigr)\ge0\qquad(\deg p\le k),
\]
and with $\omega(p^*)=\overline{\omega(p)}$. By the noncommutative Positivstellensatz for linear constraints \cite{HKM}, which was used in the same way in \cite{LaiLim}, $\eta_{n,m}$ is the largest value of $|\omega(X_m(y))|$. The program is invariant under permutations of the variables, so one can restrict to invariant functionals. Such a functional is given by one number for every set partition of the positions in a word, and the same number belongs to the mirror image of the set partition. This leaves at most $50$ unknowns for $m\le5$ and at most $635$ for $m\le7$, for every $n$.

The computed values are $1$, up to the accuracy of the solver, for all $m\le7$ and $m\le n<2\lceil m/2\rceil^2$ except for the seven pairs in the following table. For larger $n$ the inequality holds by \cite{Zhong}.
\begin{center}
\renewcommand{\arraystretch}{1.18}\small
\begin{tabular}{@{}l@{\qquad}cccccc@{}}
\toprule
&$n=5$&$n=6$&$n=7$&$n=8$&$n=9$&$n=10$\\
\midrule
$m=5$&$1.2054$&$1$&$1$&$1$&$1$&$1$\\
$m=6$&&$1.4088$&$1.1472$&$1$&$1$&$1$\\
$m=7$&&&$1.8059$&$1.3192$&$1.1605$&$1.0512$\\
\bottomrule
\end{tabular}
\end{center}
With the exception of $n=m=7$ these numbers agree with $\max_\varepsilon|R_{n,m}(\varepsilon)|$. For $n=m=7$ this maximum is $1.5681$, and the numerical optimum has the opposite sign. The seven detected pairs are exactly the pairs with $m\le7$ and $\cos\frac\pi m>1-\frac1n$, and Theorem~\ref{thm:explicit} proves failure for each. The floating-point semidefinite computations do not certify equality $\eta_{n,m}=1$ for the remaining pairs outside the proved range.

\section{A question}\label{sec:question}
Theorem~\ref{thm:main} describes where the constant is large. The place where it leaves the value $1$ is a different matter. Let $m_*(n)$ be the largest number such that the inequality of Recht and R\'e holds for $n$ matrices and all $m\le m_*(n)$. By \cite{Zhong} and Theorem~\ref{thm:explicit}
\[
 \sqrt2\le\liminf_{n\to\infty}\frac{m_*(n)}{\sqrt n}\le\limsup_{n\to\infty}\frac{m_*(n)}{\sqrt n}\le\frac\pi{\sqrt2}=2.2214\ldots
\]

\begin{question}
Is $\displaystyle\lim_{n\to\infty}\frac{m_*(n)}{\sqrt n}=\frac\pi{\sqrt2}$\,?
\end{question}

The numerical table in Section~\ref{sec:small} supports a positive answer.

\end{document}